\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}
\title{Mean chord lengths beyond exponent two and the local stability of the circle}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For closed unit-speed curves in real Hilbert spaces, the circle maximizes the mean of the $p$th power of chords at every fixed arclength separation when $0<p\le12/5$. We also determine the full local stability diagram in the uniform unit-tangent topology. For length $2\pi$ and separation $2v\in(0,\pi]$, the critical exponent is $3/\sin^2v$. At that exponent the circle is a strict local maximum precisely when $\sin^2v>15/19$. The exceptional equality $\sin^2v=15/19$ is decided by a sixth-order variation.
\end{abstract}
\begin{theorem}\label{thm}
Fix a real Hilbert space of dimension at least two and $0<v\le\pi/2$. On absolutely continuous unit-speed closed curves of length $2\pi$, set
\[
 J_p(\gamma)=\E_s\left\|\frac{\gamma(s+v)-\gamma(s-v)}{2\sin v}\right\|^p,
\]
where $\E_s$ is normalized measure on $\mathbb R/2\pi\mathbb Z$.
For $0<p\le12/5$, $J_p\le1$ with equality precisely for circles. Put $y=\sin^2v$ and $P=3/y$. In the essential-supremum unit-tangent topology, the circle is a strict local maximum modulo congruences for $0<p<P$, and also for $p=P$ if and only if $y>15/19$. In the remaining cases there are planar smooth strictly convex examples arbitrarily smoothly close to the circle with $J_p>1$.
\end{theorem}
The global range $p\le2$ was known \cite{EHL}. Our local threshold differs from that stated in \cite[Theorem~2]{EFH}; the relation between the calculations is given below. The global threshold beyond $12/5$ is not determined here.

\section{The global bound}
Write $T=\gamma'$, so $\|T\|=1$ almost everywhere and $\E T=0$. Let
$Af(s)=(2\sin v)^{-1}\int_{-v}^v f(s+r)\,dr$. Its real Fourier multipliers are $a_k=\sin(kv)/(k\sin v)$ for $k\ne0$ and $a_0=v/\sin v$. Then $a_1=1$ and $|a_k|<1$ for $|k|\ge2$, by averaging $|k|$ distinct-in-succession unit vectors with phase increment $2v$. In fact $a_k\ge-1/3$ for $k\ne0$. This is immediate for $k=1,2,3$; for $k\ge4$ with $a_k<0$ and $k\sin v<3$ we have
\[
 \pi\le kv<k\arcsin(3/k)\le4\arcsin(3/4)<4\pi/3,
 \qquad k\sin v\ge k\sin(\pi/k)\ge2\sqrt2 .
\]
Here $\arcsin x/x$ is increasing, and $\sin x/x$ decreasing on the respective intervals; if $k\sin v\ge3$ the bound is automatic.

Set $Z=AT$ and $D=1-\E\|Z\|^2$. Parseval and $(1-a)^2\le2(1-a^2)$ for $-1/3\le a\le1$ imply
$\E(\|Z\|-1)^2\le\E\|Z-T\|^2\le2D$.
Also $\|Z\|\le \pi/2< M=11/7$. For $p=12/5$, let
$F(t)=t^p-1-p(t^2-1)/2$. Because $F(1)=F'(1)=0$ and $F''$ is increasing, the integral Taylor formula makes $F(t)/(t-1)^2$ increasing on $[0,M]$ (with continuous extension at $1$). At $t=M$ its value $K$ is less than $3/5$, by the exact comparison $11^{12}<49\cdot145^5$. Consequently
\[
 J_{12/5}\le1-(6/5-2K)D .
\]
Monotonicity of power means gives the smaller exponents. Equality forces $D=0$, hence $T=b\cos s+c\sin s$ with $b,c$ orthonormal from the unit-speed condition. Integration gives a circle.

\section{Second variation and comparison with the published threshold}
In the plane, write $T=e^{is+i\phi(s)}$, with real $\phi$, mean zero after a rotation, and $\delta=\|\phi\|_\infty$ small. Closure and $|e^{ix}-1-ix|\le x^2/2$ give $|\widehat\phi_1|\le\E\phi^2/2$. If $\phi_n$ is the real frequency $n$ component, then
\begin{align}
 J_p-1&=\frac p2\sum_{n\ge1}Q_n(p)\E\phi_n^2+O_{p,v}(\delta\E\phi^2),\
 Q_n(p)&=-1+\frac{a_{n+1}^2+a_{n-1}^2}{2}
                 +\frac{(p-2)(a_{n+1}-a_{n-1})^2}{4}.
\end{align}
Indeed, after multiplication by $e^{-is}$ the linear part is $U=i e^{-is}A(e^{is}\phi)$ and the quadratic part is $V=-e^{-is}A(e^{is}\phi^2)/2$. The averages of their real parts are $0$ and $-\E\phi^2/2$, respectively. The quadratic term of $|1+z|^p$ is $p(|z|^2+(p-2)(\operatorname{Re}z)^2)/2$. On frequency $n$, the averages of $|U|^2$ and $(\operatorname{Re}U)^2$ are the corresponding terms in $Q_n$ times $\E\phi_n^2$, before the factor $p-2$. Distinct frequencies are orthogonal in these averages. Boundedness of $A$ on $L^1,L^2,L^\infty$ bounds the remainder by the quantity stated.

For $n=2$, $a_1=1$, $a_3=1-4y/3$, giving $Q_2(p)=4y(py-3)/9$. The smooth perturbation $\phi=\varepsilon\sin2s$ closes exactly by its half-period symmetry and has positive curvature for small $|\varepsilon|$. Its second-order coefficient is $py(py-3)/9$, in particular $p(p-3)/9$ for half-perimeter chords.

In the notation $T_{\rm E}(n,u,q)$ of \cite[eq.~(9)]{EFH}, set $u=2v$ and $W=(n^2-1)^2y$. Direct substitution gives
\[
 T_{\rm E}(n,2v,q)=
 -2W(2-a_{n+1}^2-a_{n-1}^2)+2(q-2)W(a_{n+1}-a_{n-1})^2
 =4W Q_n(2q-2).
\]
Thus at the same exponent, the published expression has twice the coefficient on the term involving $p-2$. The factor is not a difference of normalizations, since the other term agrees. In particular, the formula $1+3/(2y)$ of \cite[Theorem~2]{EFH} (equal to $5/2$ at $y=1$) becomes $3/y$.

For completeness, the higher-mode sign can be checked as follows. With $n\ge3$, $N=n^2$, $u=2v$, set $S=-8yW Q_n(P)$. This is exactly $S(n,u)$ of \cite{EFH} after the preceding exponent conversion. Trigonometric addition gives
\[
 S=B+4[3-2(N+2)y]\cos(nu)+12n\sin u\sin(nu),
 \quad B=-12+8(N-1)y(Ny-2).
\]
For $Ny>4$, $B>0$, and the difference of its square and the squared oscillatory amplitude is
$64N(N-1)^2y^3(Ny-4)>0$. For $Ny\le4$, write $\cos(nu)=\sum_{j=0}^n(-1)^jc_j y^j$, with
$c_0=1$ and $c_{j+1}/c_j=2(N-j^2)/[(j+1)(2j+1)]$ from the Chebyshev differential equation. Use $12n\sin u\sin(nu)=-24y(1-y)(d/dy)\cos(nu)$ to obtain cancellation through degree three. The coefficient of $y^k$, $4\le k\le n+1$, is
$(-1)^k8(k-3)(N-1)c_{k-1}/k$. The ratio between consecutive absolute terms is at most
$8(k-2)/[(k+1)(k-3)(2k-1)]\le16/35$.
The alternating sum is strictly positive, including $Ny=4$.
Thus $Q_n(P)<0$ for all $n\ge3$ and, since the multipliers decay, they are uniformly negative for fixed $v$. Monotonicity in $p$ yields the same conclusion below $P$, where the second mode is also negative. The first mode is controlled by closure, and the remainder is absorbed for small $\delta$.

\section{The critical exponent}
At $p=P$, take $h=\varepsilon\sin2s+c\varepsilon^2\sin4s$. Then $J_P(h)$ is even in $\varepsilon$ by shifting $s$ by $\pi/2$, and its fourth-order coefficient is $C+Bc+Ac^2$, where in this section
\[
 A=-\frac{16y(5-4y)}{25},\quad
 B=4-\frac{28y}{5}+\frac{488y^2}{225},\quad
 C=-\frac12+\frac{3y}{10}+\frac{11y^2}{225}.
\]
At $c_*= -B/(2A)$ this coefficient becomes
\[
 H(y)=\frac{(15-19y)(3-2y)(3-y)(15-14y)}{324y(5-4y)}.
\]
For $y=15/19$, $c_*=1/2$ and the variation
$h=\varepsilon\sin2s+\frac12\varepsilon^2\sin4s+
\frac38\varepsilon^3\sin6s$ gives
$J_P(h)=1+\frac{1251}{672182}\varepsilon^6+O(\varepsilon^8)$.
All these perturbations are closed and strictly convex for small $\varepsilon$. They prove instability for $y\le15/19$ at the critical exponent.

Here are exact finite expressions verifying these coefficient evaluations. Put $t=e^{2is}$, $X_j=(t^j-t^{-j})/2$, and expand
$E=\sum_{r=0}^{m}(\varepsilon X_1+c\varepsilon^2X_2+
d\varepsilon^3X_3)^r/r!$ modulo $\varepsilon^{m+1}$.
Multiply every coefficient of $t^j$ by $a_{|2j+1|}$ to obtain $V(t)$. The desired coefficient of order $m$ is
\[
 [\varepsilon^m t^0]\sum_{r=0}^m
 \binom{P/2}{r}\bigl(V(t)V(t^{-1})-1\bigr)^r.
\]
Only odd multipliers occur: $a_{2l+1}=F_l/(2l+1)$ with
$F_0=1$, $F_1=3-4y$, and $F_l=(2-4y)F_{l-1}-F_{l-2}$.
For $m=4$, $d=0$, the values at $c=-1,0,1$ are respectively
\[
 -\tfrac92+\tfrac{27y}{10}+\tfrac{11y^2}{25},\qquad
 C,\qquad \tfrac72-\tfrac{17y}{2}+\tfrac{43y^2}{9}.
\]
For $m=6$, $y=15/19$, $c=1/2$, the values at $d=-1,0,1$ are respectively
$-10422600/6385729$, $-14760/130321$, and $-2280648/6385729$.
Each dependence on the interpolated variable is at most quadratic by degree counting.

For stability when $H(y)<0$, shift the parameter to write the second harmonic of any small zero-mean angle as $\varepsilon\sin2s$ and decompose $\phi=h+w$ for $h$ defined with $c=c_*$. The remainder has no mean or second harmonic. Both angles satisfy closure, so subtracting their closure equations gives
$|\widehat w_1|\le C\delta\|w\|_2$, where $\delta=\max(\|\phi\|_\infty,\|h\|_\infty)$. This uses the pointwise estimate
$|e^{i\phi}-e^{ih}-iw|\le C\delta|w|$. The Hessian at any angle on the segment from $h$ to $\phi$ differs from that at zero by at most $C\delta\|w\|_2^2$ on the pair $(w,w)$: apply the chain rule, boundedness of $A$ on $L^1,L^2,L^\infty$, and uniform smoothness of the power function away from zero. The negative mode gap yields
\[
 J_P(\phi)\le J_P(h)+J_P'(h)[w]-\kappa\|w\|_2^2
\]
for some $\kappa>0$. The first two terms in the Taylor expansion of $J_P'(h)[w]$ in $\varepsilon$ vanish by stationarity and the second-mode kernel. At order two, translation invariance forces frequencies zero or four in $w$, and reflection $\phi(s)\mapsto-\phi(-s)$ excludes the cosine. The sine coefficient is $B+2Ac_*=0$ by differentiating the quartic expression in $c$. The Taylor remainder is $O(|\varepsilon|^3\|w\|_2)$ by differentiating the smooth finite-dimensional path $h$ in the $L^2$ dual norm. Absorbing it gives the upper bound
$1+H(y)\varepsilon^4+O(\varepsilon^6)-(\kappa/2)\|w\|_2^2$,
which is strict unless $\phi=0$.

\section{Reduction to the tangent plane}
Let $T$ be essentially uniformly $\delta$-close to a circular unit tangent in a real Hilbert space. Its two first real Fourier coefficients span a plane $L$ which is $O(\delta)$-close to the original plane, by orthonormalizing those coefficients. With $b$ the normal projection of $T$, we have $\E b=0$ and no first harmonics in $b$. Write
$T=(1+\eta)t+b$ where $t$ is a planar unit tangent (not necessarily closed) and $\eta=-\|b\|^2/2+O(\delta^2\|b\|^2)$. In orthonormal coordinates on $L$, $t=e^{is}+O(\delta)$ uniformly. If $\rho=\sup_{k\ge2}|a_k|<1$, then
$\E\|Ab\|^2\le\rho^2\E\|b\|^2$. Planar and normal components stay orthogonal after applying $A$. The first-order change due to $A(\eta t)$ is
$p\operatorname{Re}\E[e^{-is}A(\eta t)]=-(p/2)\E\|b\|^2+O(\delta\E\|b\|^2)$, by self-adjointness and $a_1=1$. The normal component contributes
$(p/2)\E\|Ab\|^2$ to this accuracy. To bound the Taylor errors use $At=e^{is}+O(\delta)$,
$\|A(\eta t)\|_\infty=O(\delta^2)$, $\|A(\eta t)\|_1=O(\E\|b\|^2)$ and $\|Ab\|_\infty=O(\delta)$. Hence $J_p(T)\le J_p(t)-c\E\|b\|^2$ for $c>0$ when $\delta$ is sufficiently small.

Finally, $|\E t|=|\E(\eta t)|=O(\E\|b\|^2)$. Correct closure by
$t_*=te^{i(\alpha\cos s+\beta\sin s)}$, solving $\E t_*=0$ with
$|\alpha|+|\beta|=O(|\E t|)$. The inverse function theorem applies uniformly because at the reference circle the Jacobian has columns $i/2,-1/2$, with uniformly bounded second derivatives near it. Stationarity at the circle and smooth dependence on small angles imply
$|J_p(t_*)-J_p(t)|\le C\delta\E\|b\|^2$, which is absorbed by the strict loss. This proves the higher-dimensional stability assertions, and the planar perturbations already give instability. Hilbert-valued Fourier arguments apply inside the separable essential closed span of the strongly measurable tangent.

\noindent AI assistance was used.
\end{document}